\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={Sharp bounds on the change in subtree density under edge addition},pdfauthor={Joshua Wicoff},pdfsubject={The two sharp constants in Problem 1 of Cameron and Mol}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}

\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}Sharp bounds on the change in subtree\\[3pt]density under edge addition\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}Adding one edge to a connected graph changes its mean subtree order, divided by the graph order, by strictly between \(-1/3\) and \(1/2\). Both endpoints are sharp. This resolves Problem 1 of Cameron and Mol and disproves their proposed upper value of \(1/6\). We prove a stronger comparison conditional on the new edge. The proof counts extensions of trees at bridges and compares intervals and gaps along the chain of bridges bypassed by the edge.\par\endgroup

\sect{1}{The change caused by one edge}
A subtree of a finite simple undirected graph is any nonempty tree subgraph. We count singletons and distinguish trees with the same vertices but different edges. Write \(\mu(X)\) for the mean order of a uniformly chosen subtree, and \(\mu(X,F)\) for the mean conditional on containing a specified tree \(F\). Put \(\operatorname{Den}(X)=\mu(X)/|V(X)|\).

\lead{Theorem}Let \(G\) be connected of order \(n\), let \(u,v\) be distinct nonadjacent vertices and put \(H=G+e\) with \(e=uv\). Then
\[
 -\frac{n-2}{3n}<\Delta:=\operatorname{Den}(H)-\operatorname{Den}(G)<\frac12.
\]
Over all such choices the infimum is \(-1/3\) and the supremum is \(1/2\).

Cameron and Mol [1, \S5, Problem 1] ask for the sharp bounds. Their double broom gives the negative limit. Closing an ordinary path gives a positive limit of \(1/6\), the suggested upper endpoint. Already on a path of order seven, joining vertices 2 and 6 changes the subtree count and order sum from \((28,84)\) to \((68,284)\). Indeed the five-cycle has ten paths using the new edge, of mean order four, with two optional pendant vertices. Thus \(\Delta=20/119>1/6\). A different choice of attachments gives the full limit in Section 7.

Let the old class consist of the subtrees of \(G\), and the added class of the subtrees using \(e\). Denote their counts by \(A,B\) and their means by \(\mu=\mu(G),\nu=\mu(H,e)\). The identity
\[
 n\Delta=\frac B{A+B}(\nu-\mu)
\]
reduces the problem to proving \(-(n-2)/3\le\nu-\mu<n/2\). We use conditioning and decomposition at bridges. For related rooted estimates see [2, Proposition 2.1], and for weighted edge comparisons on special graph classes see [3]. The question here concerns a specified edge. It does not ask for the existence of an improving edge.

For orientation, the lower estimate comes from two ways to extend a rooted tree towards a missing vertex. For the upper estimate a count of marked extensions reduces the problem to bridge cut sizes. The difficult bridges are those that cease to be bridges when \(e\) is inserted. They form a chain, for which we count old intervals and complementary gaps.
\newpage
\sect{2}{The lower estimate}
Take a connected graph \(X\) and a specified vertex or nonbridge edge \(F\), viewed as a tree of order \(f\). Remove the bridges of \(X\), and let \(K\) be the component containing \(F\), of order \(k\). It is bridgeless since every nonbridge belongs to a cycle. The components after bridge removal contract to a tree. Thus each component of \(X-V(K)\) is a branch joined to \(K\) by a single bridge.

For \(x\in K\), take \(x\) together with all branches attached there and their joining bridges. Let \(w_x,c_x\) be the count and mean order of subtrees in this graph containing \(x\), and let \(L=\sum_{x\in K}c_x\). In any rooted connected graph the rooted trees realize every order from one to the graph order, by growing a spanning tree from the root. Hence the \(j\)-th smallest order is at most \(j\). In particular
\[
 c_x\le(w_x+1)/2,\qquad 3c_x\le2w_x+1 .
\]

\lead{Two extensions}Every subtree meeting \(K\) intersects it in a tree \(U\), since a simple path cannot leave and return across a bridge. Given \(U\), the attached choices at its vertices are independent and uniform. Conditional on containing \(F\), let \(q_x\) be the probability that \(x\) is missing. Then \(\mu(X,F)=L-\sum_x c_xq_x\).

For each full tree containing \(F\) but missing \(x\in K\), the component of \(K-V(U)\) containing \(x\) has at least two edges to \(U\). Fix two. For each, extend across it and then by a fixed simple path inside the component to \(x\), using no attachments at new internal vertices and any of the \(w_x\) choices at \(x\). Mark the first added edge. Cutting the mark recovers the input on the side of \(F\). Inside the core the opposite side is just the added path, with far end \(x\), possibly a singleton. This recovers the crossing choice and final attachment too.

In an output with core tree \(U\) there are at most \(|V(U)|-f\) possible marks. Averaging this injection gives \(2\sum_x w_xq_x\le k-f-\sum_x q_x\). Consequently
\begin{equation}
 \mu(X,F)\ge L-(k-f)/3. \tag{1}
\end{equation}

\lead{Comparison}We first prove \(\mu(X)\le\mu(X,r)+(|V(X)|-1)/3\) by induction, starting with a singleton. Use \(F=\{r\}\). Trees meeting \(K\) have mean at most \(L\). For a branch \(Y\) let \(w,c\) be the rooted count and mean at its entry. Its contribution to \(L\) is \(wc/(w+1)\), allowing the empty choice. Thus \(L\ge 1+wc/(w+1)\ge c\). Induction gives
\(\mu(Y)\le L+(|V(X)|-k)/3\). Averaging the classes and applying (1) proves the assertion.

Apply this argument to \(X=H,F=e\). Deleting \(e\) changes only the allowed core trees, leaving all attachments unchanged. Hence the same averaging gives \(\mu\le L+(n-k)/3\), while (1) gives \(\nu\ge L-(k-2)/3\). This proves the lower estimate.
\newpage
\sect{3}{A bridge estimate for the upper bound}
For connected \(X\) write \(J(X)\) for the sum over its bridges of the products of the two component orders after cutting the bridge. Put \(d=n-\nu\), the expected number of omitted vertices in the added class. We shall prove
\begin{equation}
 (n+1-2\mu)A\le J(G)<A(1+2d). \tag{2}
\end{equation}
Together these give \(\mu>n/2-d\), as needed.

\lead{Old trees}For every old tree \(U\) and missing vertex \(x\), consider the component of \(G-V(U)\) containing \(x\). If it has two or more edges to \(U\), choose two and give each weight \(1/2\). Otherwise give the sole edge weight one. Extend along the chosen edge and a fixed path in the component to \(x\), marking the first edge directed out of \(U\). The directed mark recovers \(U\) on the tail side and \(x\) as the far end on the head side. A unique crossing is a bridge, and two crossings to one component lie on a cycle. Thus a nonbridge in an output receives at most unit weight combining both directions.

For a bridge with shores of sizes \(s,t\), let \(L,R\) count the trees in the two shores rooted at their respective bridge ends. Across all outputs, the weight arriving at this bridge is \(Lt+Rs\), by choosing any such rooted tree and any vertex on the other shore. The number of outputs containing it is \(LR\). Since \(L\ge s,R\ge t\), the excess over one per occurrence is
\[
 Lt+Rs-LR=st-(L-s)(R-t)\le st .
\]
The total weight is \(A(n-\mu)\) and the number of edge occurrences is \(A(\mu-1)\). Subtraction proves the first inequality in (2).

\lead{Rooted omission lemma}Suppose \(X\) has \(a\) subtrees in all and \(b\) is the expected number of omitted vertices in a uniform tree containing a specified root. Then \(J(X)\le2ab\).

Root the tree of bridgeless components at the component containing the root. For a bridge leading to a descendant branch of order \(x\) with \(w\) rooted choices at its entry, assign charge \(x/(w+1)\le1\). Its cut product divided by \(a\) is at most this charge, since the other side has at least \(|V(X)|-x\) trees through the attachment, each with \(w+1\) extensions.

Induct upwards. Let \(C\) be the sum of charges strictly below this bridge. It is at most \(x-1\), by counting distinct entry vertices. If the parent attachment is present, the branch is either omitted or sampled as a uniform rooted tree. By induction the conditional mean of twice its omissions is at least
\[
 \frac{2x+wC}{w+1}\ge \frac{x}{w+1}+C.
\]
If the attachment is absent, all \(x\) vertices are missing, also sufficient. These probabilities follow by fixing the outside tree. Summing at the root proves the lemma. \fin

\newpage
\sect{4}{Surviving bridges and the chain}
Call the bridges of \(G\) separating \(u\) from \(v\) the lost bridges. Exactly these cease to be bridges in \(H\). From here on \(k\) denotes their number, \(K\) the vertex set of the bridgeless component of \(H\) containing \(e\), and \(R=|K|\). Since \(e\) is on a cycle, \(G[K]\) is connected. Let \(F\) range over exterior branches, the components outside \(K\), each with its unique attaching bridge. In the added class write \(d_0,d_F\) for expected omissions in \(K,F\), so \(d=d_0+\sum_F d_F\).

For one branch put \(s=|V(F)|,\ N=n-s\), and let \(a,w\) count respectively all its trees and those through its entry. For the complementary graph in \(G\) write \(A',q\) for the analogous counts, rooting at the attachment. The complement is connected, so
\[
 A=A'+qw+a,\qquad q\ge N,\qquad A'\ge N(N+1)/2,
\]
the last inequality by paths and singletons in a spanning tree. Given a tree outside the branch containing \(e\) and the attachment, the extensions are the \(w\) rooted choices or the empty choice. Counting one choice of every size from zero to \(s\) gives
\(2d_F\ge s(s+1)/(w+1)\), also valid when the attachment is missing.

Let \(J_F\) include the cut products in \(G\) for the attaching bridge and all bridges in \(F\). An internal bridge cutting off \(x\) descendants contributes \(x(s-x)+Nx\). The sum of these \(x\)'s is at most \(s(s-1)/2\), since each vertex is counted at most its distance from the entry in a spanning tree, and the \(j\)-th smallest distance is at most \(j-1\). By the rooted omission lemma \(J(F)\le2ad_F\), as allowing absence can only increase omissions. Thus \(J_F\le 2ad_F+Ns(s+1)/2\). With \(E_F=2A d_F-J_F\) we obtain
\begin{align}
 E_F&\ge s(s+1)\left(\frac{A'+qw}{w+1}-\frac N2\right)\notag\\
 &\ge\frac{s(s+1)}2\left(N+\frac{N(N-1)}{w+1}\right)
 \ge\frac{s^2N(N-1)}{2w}, \tag{3}
\end{align}
using \(w\ge s\). Writing \(M\) for the sum of lost cut products, it remains by (2) to show
\begin{equation}
 M<A(1+2d_0)+\sum_F E_F . \tag{4}
\end{equation}
For \(k\le2\), \(M\le kn^2/4<A\) suffices. Suppose \(k\ge3\).

Cutting just the lost bridges in \(G\) gives pieces \(X_0,\ldots,X_k\) in order from \(u\) to \(v\). They lie along the unique path in the tree of components. The core of \(X_i\) is \(X_i\cap K\), connected and bridgeless because all old cycles survive. The two ports of a piece are the endpoints in it of the chain bridges, using \(u,v\) as the outer ports. They belong to the core and may coincide.

\newpage
\sect{5}{Two counts along the chain}
Write \(r_i=1+y_i\) for the core orders, \(Y=\sum_i y_i\), so \(R=k+1+Y\). Let \(c_i=r_i(r_i+1)/2\).

\lead{Core estimates}A connected bridgeless simple graph of order \(r\) has at least \(r\) spanning trees. In a fixed spanning tree exchange each edge in turn with a nontree edge across its cut. The missing edge distinguishes the new trees. Also, at least \(r(r+1)/2\) trees contain any specified root. Start at that root and successively adjoin a path with old ends and \(b\ge1\) new interior vertices, allowing equal ends. Such a path exists until spanning since each outside component has two crossings. Each current graph remains bridgeless. From order \(h\) extend each of at least \(h\) spanning trees by one nonempty prefix from either end, or by two positive prefixes of total length at most \(b\). At least one edge remains unused, so the choices are distinct even for equal ends. This adds at least \(h(2b+b(b-1)/2)\ge hb+b(b+1)/2\) rooted trees, proving the claim.

For vertices at distance \(p\), no two consecutive distance layers up to \(p\) can be singletons, since their joining edge would be a bridge. Thus \(r\ge p+1+\lceil p/2\rceil\). A shortest \(u,v\) path in \(G\) uses no exterior branch. Its length \(\ell\) satisfies \(k\le\ell\le k+2Y/3\le R-1\).
Let \(W_i\) count trees of \(X_i\) containing both ports. Then \(W_i\ge r_i\) by core spanning trees. The number of old trees containing both \(u,v\) is \(P=\prod_i W_i\), as every chain bridge is forced. Put \(Z=B/P\).

\lead{A shortest path}Remove \(e\) from an added tree. On a fixed shortest path from \(u\) to \(v\), take the first vertex of the \(v\)-component and the last preceding vertex of the \(u\)-component. The \(g\) interior vertices of this segment are omitted core vertices. Adjoin the segment to obtain an old tree counted by \(P\). Its two positions and the resulting tree recover the input by deleting the segment edges and interior vertices and restoring \(e\).

For fixed \(g\) there are at most \(\ell\) starts. Divide the number of such inputs by \(\ell P\) to get \(0\le b_g\le1\). Since \(b_h b_g\le b_g\) for \(h<g\) and \(\sum_g b_g=Z/\ell\),
\[
 (\textstyle\sum_g b_g)^2\le\sum_g(1+2g)b_g
 \le(1+2d_0)\sum_g b_g,\qquad 1+2d_0\ge Z/\ell . \tag{5}
\]

\lead{Gaps}For \(i\ne j\) let \(M_{ij}\) be the product of \(W\)'s strictly between the indices, with empty product one. For \(i<j\), use pieces \(0,\ldots,i\) and \(j,\ldots,k\), taking both ports in every retained piece. Join consecutive pieces on each side and add \(e\). The absent chain bridges distinguish the pairs, so counting \(P/M_{ij}\) choices per pair gives
\[
Z\ge\sum_{i<j}1/M_{ij}\ge k. \tag{6}
\]

\newpage
\lead{Intervals}For old trees meeting exactly pieces \(i\) through \(j\), \(i<j\), there are \(M_{ij}\) interior choices. At either end require the inward port. Use a core-only rooted choice at each end, or at just one end replace this by a core spanning tree with exactly one branch \(F\) joined on. The possibilities are disjoint by extreme indices and branch use at those ends. Thus
\[
A\ge A_*+\sum_F r_i w U_i,\qquad A_*=\sum_{i<j}c_i c_j M_{ij},\qquad U_i=\sum_{j\ne i}c_j M_{ij}. \tag{7}
\]
Here and below \(i\) in a branch term denotes the index of its attachment and \(w\) is its rooted count. Interior choices can include their own branches.

\sect{6}{Estimating the lost products}
Each vertex pair contributes its index distance to \(M\), one for each separating lost bridge. The contribution from \(K\) alone is \(M_0=\sum_{i<j}(j-i)r_ir_j\). We first show
\[
A_*Z/\ell>M_0. \tag{8}
\]
By (6), Cauchy's inequality and \(\sqrt{c_i}\ge1+y_i/\sqrt2\),
\[
\sqrt{A_*Z}\ge\sum_{i<j}\sqrt{c_i c_j}\ge C=\frac{k(k+1)}2+\frac{kY}{\sqrt2}+\frac Q2,\qquad Q=\sum_{i<j} y_i y_j,
\]
where the last expression defines \(Q\). Put \(V=\min(Q,Y^2/4)\). Expanding \(M_0\) gives
\[
M_0\le M_* = \frac{k(k+1)(k+2)}6+\frac{k(k+1)}2Y+kV.
\]
The linear coefficient is maximal at an end. The quadratic part is at most \(kQ\), and at most \(kY^2/4\) by summing the products of the two masses at each cut.

In \(C^2-(k+2Y/3)M_*\) the constant term is \(k^2(k^2-1)/12\ge6\). The coefficient of \(Y\) is \(k(k+1)[k/\sqrt2-k/2-(k+2)/9]>0\) for \(k\ge3\). The degree-two part satisfies
\[
\frac{k(k-2)}6Y^2+\frac{k(k+1)}2 Q-k^2 V\ge \frac{k(k-5)}6V\ge -Q.
\]
Here \(Y^2\ge4V\) and \(Q\ge V\). The degree-three part is at least \(k(1/\sqrt2-2/3)YQ\ge0\). The last term is \(Q^2/4\), and \(Q^2/4-Q\ge-1\). This proves (8).

\lead{Exterior pairs}Write \(D_i=\sum_j r_j|j-i|\). For a branch \(F\) at \(i\) let \(m_F\) equal \(D_i\) plus half the sum of distances in index from \(i\) to vertices of the other branches. Then
\[
M=M_0+\sum_F s m_F,\qquad m_F\le D_i+(N-R)k/2.
\]

\newpage
Completing the square in (3), for each branch we have
\[
s m_F-E_F\le \frac{w m_F^2}{2N(N-1)}. \tag{9}
\]
We give two estimates for the same term \(U_i\) in (7). For each \(j>i\), group the terms \(1/M_{aj}\) of (6) with \(i\le a<j\). For \(j<i\) take \(1/M_{ja}\) with \(j<a\le i\). For fixed \(i\) the groups are disjoint, and each term in group \(j\) is at least \(1/M_{ij}\). Hence by Cauchy's inequality
\[
\sqrt{ZU_i}\ge\sum_{j\ne i}\sqrt{c_j|j-i|}\ge\frac{D_i}{\sqrt{2k}}\ge\sqrt{\ell/2}\,\frac{D_i}{\sqrt{R(R-1)}}. \tag{10}
\]
We used \(\sqrt{c_j}\ge r_j/\sqrt2,\ |j-i|\le k\) and \(k\ell\le R(R-1)\). Our second estimate is
\[
\sqrt{r_i Z U_i}\ge \sqrt{\ell/2}\,k/2. \tag{11}
\]
If \(\ell\le16k/9\), integrate \(\sqrt{x}\) on each side of \(i\). The sum in (10) is at least
\[
 \frac23\big(i^{3/2}+(k-i)^{3/2}\big)\ge\sqrt2\,k^{3/2}/3 ,
\]
which suffices. Otherwise \(Y>7k/6\). Moving outwards on either side,
\(M_{ij}\ge1+\sum_p y_p\), summing strictly between \(i,j\). Multiply the one by \(c_j\ge1+y_j^2/2\) and the sum by \(c_j\ge y_j\). Summing gives the number of indices on that side plus at least half the square of their total \(y\)-mass. Adding the sides yields \(U_i\ge k+(Y-y_i)^2/4\). Consequently
\[
r_i U_i\ge k y_i+(Y-y_i)^2/4\ge k^2/8+kY/12\ge k\ell/8.
\]
Indeed the minimum over \(0\le y_i\le Y\) of \(k y_i+(Y-y_i)^2/4\) is \(Y^2/4\) for \(Y\le2k\) and \(kY-k^2\) otherwise. Both suffice when \(Y>7k/6\). Now \(Z\ge k\) proves (11).

Since \(\sqrt{N(N-1)}\ge\sqrt{R(R-1)}+N-R\) by squaring, \(m_F/\sqrt{N(N-1)}\) is bounded by the larger of \(D_i/\sqrt{R(R-1)}\) and \(k/2\). Equations (9)--(11) therefore give
\[
r_i w U_i Z/\ell\ge \frac{w m_F^2}{2N(N-1)}\ge s m_F-E_F.
\]
Summing and using (5), (7) and (8),
\[
A(1+2d_0)\ge AZ/\ell>M_0+\sum_F(s m_F-E_F)=M-\sum_F E_F.
\]
This proves (4), hence (2) and the strict upper estimate. \fin

\newpage
\sect{7}{Two limiting families}
For both constructions we use the following count. On a cycle of order \(m\), there are \(j\) paths of length \(j\) through a specified edge for \(1\le j<m\), by positioning that edge in the path. Their total count and mean order are
\[
 Q=\frac{m(m-1)}2,\qquad
 \frac{\sum_{j=1}^{m-1}j(j+1)}{Q}=\frac{2(m+1)}3 .
\]

\lead{Decrease}For the construction of Cameron and Mol [1, Theorem 3.1], take a path of \(m=t^2\) vertices with \(t\) new leaves at each end, \(t\ge2\) integral. Set \(n=m+2t\), \(W=2^t\), and join the path endpoints. The old trees meeting both ends number \(W^2\) and have mean order \(m+t\). Those meeting just one end number \(2(m-1)W\). Those meeting neither number \((m-2)(m-1)/2+2t\). Since \(t^2/W\to0\), the old density tends to one.

The added class has \(QW^2\) trees of mean order \(2(m+1)/3+t\). Its proportion tends to one and its density tends to \(2/3\), giving \(\Delta\to-1/3\).

\lead{Increase}Now take a path of \(N=a+m\) vertices in order, with \(h\) leaves attached only to vertex 1. Add the edge from \(a+1\) to \(N\), where \(m\ge3\) and \(a,h\ge1\). Put \(n=N+h\) and \(W=2^h\). Old trees through vertex 1 take a prefix and a leaf subset. The rest are intervals away from vertex 1 or individual leaves. Thus
\[
 A=WN+(N-1)N/2+h,\qquad
 A\mu=WN(n+1)/2+(N-1)N(N+1)/6+h .
\]
Each counted path on the new cycle contains \(a+1\). Extend towards 1 by zero through \(a-1\) vertices, or take all \(a\) and any leaf subset. This gives
\[
 B=Q(a+W),\qquad
 \nu=\frac{2(m+1)}3+\frac{a(a-1)/2+W(a+h/2)}{a+W}.
\]
Take \(a=t^3,\ m=t^2,\ h=t\) for integers \(t\ge2\). Then \(\mu/n\to1/2\), \(B/A\sim t/2\) and \(\nu/n\to1\). Hence \(\Delta\to1/2\). The theorem concerns uniform constants across orders. Neither endpoint is attained at any finite order. \fin

\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}

\refitem{1}B. Cameron and L. Mol. \href{https://doi.org/10.1002/jgt.22621}{On the mean subtree order of graphs under edge addition}. \emph{J. Graph Theory} 96 (2021), 403--413. Numbering from \href{https://arxiv.org/abs/1911.05794v1}{arXiv:1911.05794v1}.
\refitem{2}S. Cambie, J. Jooken and S. Wagner. \href{https://arxiv.org/abs/2508.20593v2}{On the extrema of the mean subtree order of graphs}. arXiv:2508.20593v2 (2026).
\refitem{3}S. Schubr. \href{https://research.luminaryoddities.org/LO-2026-0204/v/5}{The Cameron--Mol edge-addition conjecture and order comparisons for random subtrees}. LO-2026-0204, edition 5 (2026).
\par\endgroup
\end{document}